\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,pict2e}
\definecolor{Ink}{HTML}{154B5B}
\definecolor{Warm}{HTML}{A24219}
\definecolor{Grid}{HTML}{ADB6B7}
\definecolor{Muted}{HTML}{637176}
\newcommand{\paneltitle}[1]{{\sffamily\bfseries\color{Ink}#1}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Conditioning a projected multireference alignment lift and recovering even-length signals from samples},pdfauthor={Mark Gladden}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}\newcommand{\D}{\mathcal D}
\newcommand{\dist}{\operatorname{dist}_{\D}}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\con}{\overline}

\title{Conditioning a projected multireference alignment lift and recovering even-length signals from samples}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a signal of even length, the alternating Fourier mode is invisible in every shifted observation formed by summing reflection pairs. On the subspace where that mode vanishes, we prove two distinct results. First, the projected lifting matrix of Weicht and Wein has symbolic full column rank at every power-of-two half-length at least eight. Nineteen quadratic templates and six types of two-orbit restriction suffice to certify the rank. For a Gaussian signal in unitary Fourier coordinates, these certificates also give a polynomial lower-tail bound for the Frobenius-normalized smallest singular value. Second, at every integer half-length at least five, two wrap-around cubic moments close the phase equations for a different estimator. From uniformly shifted, noisy projected observations it recovers the dihedral orbit to prescribed absolute error, with a polynomial sample bound conditional on all but a prescribed fraction of Gaussian signals. Pairing observations cancels the unknown variance bias in the power estimates. This estimator does not establish robustness of the lifting algorithm.
\end{abstract}

\section{One projection, two recovery questions}

Let $n=2d$. A detector adds the signal values at $j$ and $n-1-j$, for $0\leq j<d$, after an unobserved cyclic shift. A signal and its reflection have the same distribution of noiseless observations under a uniform shift. One ambiguity is more severe: the alternating signal contributes zero to every pair sum, even after shifting. This obstruction was already noted by Bandeira et al.\ \cite[Problem~4.7]{bandeira}. Work on the real subspace
\[
 H=\{x\in\R^{2d}:\langle x,(1,-1,\ldots,1,-1)\rangle=0\}.
\]
Write $a_k=(2d)^{-1/2}\sum_{j=0}^{2d-1}x_j\exp(-2\pi i jk/(2d))$; subscripts on Fourier coefficients are periodic. Thus $a_{2d-k}=\con a_k$ and $a_d=0$. The dihedral group $\D_n$ acts by shifts $R_\ell x(j)=x_{j-\ell}$ and reflection $j\mapsto n-1-j$. We measure absolute error by $\dist(x,y)=\min_{g\in\D_n}\|y-gx\|_2$.

Weicht and Wein \cite[Def.~5.12, Conj.~5.14]{ww} asked whether their matrix for a projected model has symbolic full column rank. At $d=8$ it already has 336 rows and 189 columns. At $d=32$ the numbers are 87,296 and 35,244. Yet a particular linear coordinate can be seen by restricting to just two reflection pairs. Products of coordinates need at most four pairs. Our first result makes this locality quantitative.

\begin{theorem}[Projected rank and conditioning]\label{thm:rank}
Let $d=2^k$, $k\geq3$. The polynomial matrix $M_{\rm pMRA}$ of \cite[Def.~5.12, Eq.~(44)]{ww}, in the stated orthonormal symmetric coordinates with its prescribed Nyquist replacement, has full column rank symbolically in the $d$ real and $d-1$ imaginary Fourier coordinates on $H$. This proves Conjecture~5.14.

\noindent For the probability bound, draw $x$ standard Gaussian on $H$, insert its \emph{unitary} Fourier coefficients $a$ into that same polynomial matrix (replacing $a_d$ by $1$ there), and put $M=M_{\rm pMRA}(a)$, $B_M=M/\|M\|_F$. There are absolute $c,C>0$ such that for $K\geq1$ and $0<t\leq1$,
\[
 \Prob\{\smin(B_M)<c\,t^2 d^{-5}K^{-95}\}
 \leq C d^4 t^{1/60}+d e^{-K^2}.
\]
In particular $\smin(B_M)\geq d^{-1000}$ with probability at least $1-d^{-1}$ for all sufficiently large powers of two.
\end{theorem}
Weicht and Wein use an unnormalized forward transform: their coefficients for the same $x$ are $\sqrt{2d}\,a$. Rescaling the free symbolic variables does not change the rank conclusion. The probability estimate is for $M_{\rm pMRA}(a)$ only; we do not transfer it to $M_{\rm pMRA}(\sqrt{2d}\,a)$ for the same draw. The rank statement supplies the hypothesized rank in \cite[Thm.~5.16]{ww} on these dimensions. That aided algorithm is given the exact third projected moment and a representative of the smaller dihedral orbit of the even Fourier coefficients. Theorem~\ref{thm:rank} does not estimate either from data. It says nothing about their separate ordinary dihedral rank conjecture \cite[Conj.~5.7]{ww}.

Our second question concerns actual observations
\begin{equation}\label{eq:obs}
 Y_i=\Pi R_{\ell_i}x+\sigma\xi_i,\qquad
 (\Pi x)_j=x_j+x_{n-1-j}.
\end{equation}
Here $\ell_i$ are independent uniform shifts, $\xi_i$ are independent standard Gaussian vectors in $\R^d$, and all are independent of one another and of $x$. The unobserved $\sigma\geq0$ is common to all observations. The projection is known. We use phases, not the matrix $M$.

\begin{theorem}[Conditional finite-sample recovery]\label{thm:sample}
Let $d\ge5$ be any integer, $x$ a standard Gaussian on $H$, $0<\rho,\zeta<1$, and $0<\epsilon\leq1$. Set
\begin{align*}
 a&=\sqrt{\rho/(4d)},\quad K=\sqrt{\log(4d/\rho)},\quad \tau=\rho/(4d),\\
 \eta&=\min\{\tau^3/128,\ \epsilon\tau^2/(128K\sqrt d)\},\quad
 \lambda=a^3\eta/32,\quad V_*=64(K+\sigma)^6,\\
 B&=2\lceil4\log(6d/\zeta)\rceil+1,\qquad b=\lceil8V_*/\lambda^2\rceil .
\end{align*}
From $N\geq2Bb$ observations an estimator using only $d,\zeta$ and the data satisfies
\[
 \Prob_x\!\left\{\Prob\!\left(\dist(x,\widetilde x)\leq\epsilon \mid x\right)
     \geq 1-\zeta\right\}\geq1-\rho .
\]
It uses $3d-4$ scalar features, $O(Nd\log d)$ real-arithmetic operations and $O(dB)$ auxiliary streaming storage, with $O(d)$ arithmetic and trigonometric operations for reconstruction before an inverse FFT. The block length used in the estimator is $\lfloor N/(2B)\rfloor$, not the unknown sufficient value $b$. Up to an absolute constant a sufficient budget is
\begin{equation}\label{eq:budget}
 (K+\sigma)^6\log(6d/\zeta)
 \big[d^9\rho^{-9}+K^2d^8\rho^{-7}\epsilon^{-2}\big].
\end{equation}
\end{theorem}

Weicht and Wein already state generic population identifiability at length sixteen \cite[Thm.~6.6]{ww}. The last step of their proof uses one wrap: $\cos\phi=\cos(\phi+16\theta)$ allows not only $16\theta\equiv0$ but also $16\theta\equiv-2\phi\pmod{2\pi}$. A second, nonparallel wrap removes the second branch. This distinction concerns the proof, not the theorem statement. Our length-sixteen example below tests a conditioning criterion, not identifiability in a new dimension.

For odd length $2q+1$, Balanov, Katz, Bendory and Edidin \cite[Thm.~3.1, Lem.~3.8]{bkbe} recover generic signals from population moments. Besides interior sign tests, they use the terminal wrap $(1,q,q)$ and the consistency wrap $(2,q-1,q)$ in their Eqs.~(3.12) and (3.23). Their Corollary~1.2 gives the sixth-power high-noise scaling; their Section~4 studies finite-sample moment fitting with Gaussian debiasing. We use their interior comparisons. At even length, with $m=d-1$, the two odd-length endpoint formulas no longer wrap. Instead we invert the readings at $(2,m,m)$ and $(3,m-1,m)$ and bound the effect of sampling error on this inversion. Earlier work on complex bispectra in ordinary cyclic alignment \cite{bispectrum} does not supply the missing sine from projected real cosines. The exponents in \eqref{eq:budget} are sufficient, not optimal.

The population and finite-sample steps have separate precedents. For the odd detector, the powers, real cubic moments and sign recursion are given in \cite[Props.~3.2--3.3, Lem.~3.8 and Algorithm~1]{bkbe}. For the interior frequencies $1,\ldots,m$, $m\geq4$, Edidin and Katz \cite[Thm.~3.2(2)]{edidin} already give generic separation up to the continuous $O(2)$ action. For orbit recovery from noisy data, Bandeira et al.\ \cite[Thm.~2.15 and Prop.~6.7]{bandeira} give a fixed-signal sample bound and coordinatewise median-of-means moment estimates.

\paragraph{How the proofs fit together.} Sections~\ref{sec:lift}--\ref{sec:cond} prove Theorem~\ref{thm:rank}: closed two-orbit restrictions control the linear coordinates, and disjoint quadratic blocks control the remainder. Sections~\ref{sec:dct}--\ref{sec:phase} prove Theorem~\ref{thm:sample} directly from paired observations; they do not invoke the lift. Section~\ref{sec:boundary} separates an exact length-16 example for an exhaustive method from a same-input numerical comparison.

\section{Encoding the projected lift}\label{sec:lift}
Index the $d$ odd Fourier frequencies by $j=0,\ldots,d-1$ and write $z_j=a_{2j+1}$, $Jj=d-1-j$. Unordered pairs $p=(j,k)$ allow repetitions and use increasing order. Write $Jp$ for the ordered rearrangement of $(Jj,Jk)$. Set
\[
 s_p=\operatorname{sgn}(d-j-k-1),\quad f_p=s_p\widetilde a_{2(j+k+1)},\qquad
 \widetilde a_d=1,\quad \widetilde a_j=a_j\ (j\ne d).
\]
A pair of zero sign has index $\gamma(p)=0$ and contributes zero. Otherwise give $p,Jp$ the same index, except when $j+k+1\equiv d/2\pmod d$, in which case each has its own. All other indices are distinct. This explicit partition uses the disjoint union of representative classes and split pairs: the intersection printed in the description of $\gamma'$ before \cite[Def.~5.12]{ww} would be empty. Its $r=d(d+1)/4$ nonzero indices are the ones counted there.

For variables $c_1,\ldots,c_r$, let $N_{jk}=f_{(j,k)}c_{\gamma(j,k)}$ with $c_0=0$. Form $X=zz^{\mathsf T}+N$ (transpose, not adjoint). Take rows indexed by pairs $(j_1,k_1),(j_2,k_2)$ with $j_i\le k_i$, $j_1<j_2$ and $k_1<k_2$. Read from
\begin{equation}\label{eq:minor}
 X_{j_1k_1}X_{j_2k_2}-X_{j_1k_2}X_{j_2k_1}
\end{equation}
the coefficients of all $c_a$ and $c_a c_b$ ($a\le b$), denoting the resulting matrix by $T=[L\ Q]$. Its constant term vanishes. The two products give four linear and two quadratic contributions, exactly the six in (44). In orthonormal symmetric coordinates an off-diagonal product of two basis vectors has coefficient $1/\sqrt2$, a diagonal product coefficient $1$. Thus $T=MD$ up to column order, where $D$ is $\sqrt2$ on \emph{all} off-diagonal columns (including $(0,a)$ for the linear terms) and $1$ otherwise. The row count is $R=(d+1)d^2(d-1)/12$ and the column count is $r+r(r+1)/2$. All entries of $T$ have degree at most three with Gaussian-integer coefficients in real Fourier coordinates; $Q$ has degree at most two and is independent of all odd frequencies.

\section{Nineteen quadratic blocks and six local restrictions}

Put $h=d/2$, label the two-element $J$-orbits by $0,\ldots,h-1$, and tag a row by its multiset $S$ of four orbit labels. Every quadratic column belongs to a single such tag, since reflection preserves labels. All its entries vanish outside those rows. Hence $Q$ is a direct sum of blocks $Q_S$, possibly with unused zero rows. There are at most $\binom{h+3}{4}\leq d^4$ of them.

\begin{lemma}\label{lem:quad}
In every nonempty quadratic block there is a full-column minor of size at most 17 and degree at most 34 which is not identically zero on the real Fourier space.
\end{lemma}
\begin{proof}
Specialize every positive even coefficient in use to $1$ and impose conjugacy. This meets even-frequency coincidences automatically. A split between two labels $a,b<h$ occurs for same-side pairs exactly when $a+b=h-1$. A cross-side pair has $j+k+1=d+a-b$, with $|a-b|<h$, so cannot split. The split relation is a matching with no loops because $h$ is even. The block is thus determined, up to rank-preserving changes of coordinates, by the multiplicities of its labels and a partial matching on its support.

To see the qualification about coordinates, lift a permutation of labels by permuting both sides together. A possible sign change in an unsplit pair is absorbed by its variable, also changing the corresponding product columns by signs. For four distinct physical indices the three pair-products $X,Y,Z$ have a difference space with basis $X-Z,Y-Z$. A permutation induces an invertible integral change of row basis there. A repeated-index multiset gives either one independent difference up to sign, or none. This transfers rank, not a norm estimate, to the original row basis.

\textit{The certificate computation.}  For multiplicity word $(m_0,\ldots,m_{s-1})$, use indices $0,\ldots,2s-1$, reflection $i\mapsto2s-1-i$, the given matching for splits, and specialize all $z$ to zero and even coefficients to one. Construct \eqref{eq:minor} lexicographically in the pairs, assigning variable indices on first encounter of their classes. Keep precisely the quadratic columns and rows with the given multiplicity word. In each matrix take the first lexicographically independent rows (pivot columns of the transpose). The resulting square minors are summarized below. Counts in parentheses denote repeated sizes; Figure~\ref{fig:matrices} displays both templates in the $(2,2)$ row; each listed minor uses every column.
% BEGIN AUTO quadratic
\begin{center}\small
\begin{tabular}{@{}lrrrl@{}}\toprule
Label multiplicities & Matchings & Rows & $|\det|$ & Columns in the minor\\\midrule
$4$ & 1 & 1 & 1 & 1\\
$3,1$ & 2 & 4 & 1 & 2, 3\\
$2,2$ & 2 & 10 & 1 & 4, 7\\
$2,1,1$ & 4 & 16 & 1 & 6, 7, 8 (2 times)\\
$1,1,1,1$ & 10 & 32 & 4 & 12, 14 (6 times), 17 (3 times)\\
\bottomrule\end{tabular}
\end{center}
% END AUTO quadratic

For instance, the last line runs over the empty matching, six edges, and three perfect matchings. The proof files listed at the end contain all 19 matrices, selected rows and signed determinants. In the original basis at least one full-column minor is nonzero at this admissible point. This proves the claim including after all real-Fourier identifications.
\end{proof}

% BEGIN AUTO matrices
\begin{figure}[!htb]\centering\small
\setlength{\unitlength}{1pt}\begin{picture}(420,120)%
\put(0,10){\begin{picture}(0,0)%
\put(1,100){\makebox(0,0)[l]{\paneltitle{No matched labels}}}%
\put(132,100){\makebox(0,0)[l]{\paneltitle{Two matched labels}}}%
\put(7,81.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(19,84){{\color{Warm}\linethickness{.8pt}\circle{5}}}%
\put(29,84){{\color{Ink}\circle*{4.6}}}%
\put(39,84){{\color{Grid}\circle*{1.3}}}%
\put(49,84){{\color{Grid}\circle*{1.3}}}%
\put(7,73.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(19,76){{\color{Grid}\circle*{1.3}}}%
\put(29,76){{\color{Grid}\circle*{1.3}}}%
\put(39,76){{\color{Ink}\circle*{4.6}}}%
\put(49,76){{\color{Grid}\circle*{1.3}}}%
\put(7,65.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(19,68){{\color{Ink}\circle*{4.6}}}%
\put(29,68){{\color{Grid}\circle*{1.3}}}%
\put(39,68){{\color{Grid}\circle*{1.3}}}%
\put(49,68){{\color{Ink}\circle*{4.6}}}%
\put(19,60){{\color{Grid}\circle*{1.3}}}%
\put(29,60){{\color{Grid}\circle*{1.3}}}%
\put(39,60){{\color{Ink}\circle*{4.6}}}%
\put(49,60){{\color{Grid}\circle*{1.3}}}%
\put(7,49.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(19,52){{\color{Grid}\circle*{1.3}}}%
\put(29,52){{\color{Ink}\circle*{4.6}}}%
\put(39,52){{\color{Grid}\circle*{1.3}}}%
\put(49,52){{\color{Grid}\circle*{1.3}}}%
\put(19,44){{\color{Grid}\circle*{1.3}}}%
\put(29,44){{\color{Grid}\circle*{1.3}}}%
\put(39,44){{\color{Grid}\circle*{1.3}}}%
\put(49,44){{\color{Ink}\circle*{4.6}}}%
\put(19,36){{\color{Grid}\circle*{1.3}}}%
\put(29,36){{\color{Grid}\circle*{1.3}}}%
\put(39,36){{\color{Ink}\circle*{4.6}}}%
\put(49,36){{\color{Grid}\circle*{1.3}}}%
\put(19,28){{\color{Ink}\circle*{4.6}}}%
\put(29,28){{\color{Grid}\circle*{1.3}}}%
\put(39,28){{\color{Grid}\circle*{1.3}}}%
\put(49,28){{\color{Ink}\circle*{4.6}}}%
\put(19,20){{\color{Grid}\circle*{1.3}}}%
\put(29,20){{\color{Grid}\circle*{1.3}}}%
\put(39,20){{\color{Ink}\circle*{4.6}}}%
\put(49,20){{\color{Grid}\circle*{1.3}}}%
\put(19,12){{\color{Warm}\linethickness{.8pt}\circle{5}}}%
\put(29,12){{\color{Ink}\circle*{4.6}}}%
\put(39,12){{\color{Grid}\circle*{1.3}}}%
\put(49,12){{\color{Grid}\circle*{1.3}}}%
\put(9,1){\makebox(0,0)[l]{$10\times4$}}%
\put(9,-10){\makebox(0,0)[l]{\scriptsize Selected minor: $\det=-1$}}%
\put(139,81.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,84){{\color{Warm}\linethickness{.8pt}\circle{5}}}%
\put(161,84){{\color{Ink}\circle*{4.6}}}%
\put(171,84){{\color{Grid}\circle*{1.3}}}%
\put(181,84){{\color{Grid}\circle*{1.3}}}%
\put(191,84){{\color{Grid}\circle*{1.3}}}%
\put(201,84){{\color{Grid}\circle*{1.3}}}%
\put(211,84){{\color{Grid}\circle*{1.3}}}%
\put(139,73.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,76){{\color{Grid}\circle*{1.3}}}%
\put(161,76){{\color{Grid}\circle*{1.3}}}%
\put(171,76){{\color{Ink}\circle*{4.6}}}%
\put(181,76){{\color{Grid}\circle*{1.3}}}%
\put(191,76){{\color{Grid}\circle*{1.3}}}%
\put(201,76){{\color{Grid}\circle*{1.3}}}%
\put(211,76){{\color{Grid}\circle*{1.3}}}%
\put(139,65.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,68){{\color{Ink}\circle*{4.6}}}%
\put(161,68){{\color{Grid}\circle*{1.3}}}%
\put(171,68){{\color{Grid}\circle*{1.3}}}%
\put(181,68){{\color{Grid}\circle*{1.3}}}%
\put(191,68){{\color{Ink}\circle*{4.6}}}%
\put(201,68){{\color{Grid}\circle*{1.3}}}%
\put(211,68){{\color{Grid}\circle*{1.3}}}%
\put(151,60){{\color{Grid}\circle*{1.3}}}%
\put(161,60){{\color{Grid}\circle*{1.3}}}%
\put(171,60){{\color{Ink}\circle*{4.6}}}%
\put(181,60){{\color{Grid}\circle*{1.3}}}%
\put(191,60){{\color{Grid}\circle*{1.3}}}%
\put(201,60){{\color{Grid}\circle*{1.3}}}%
\put(211,60){{\color{Grid}\circle*{1.3}}}%
\put(139,49.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,52){{\color{Grid}\circle*{1.3}}}%
\put(161,52){{\color{Grid}\circle*{1.3}}}%
\put(171,52){{\color{Grid}\circle*{1.3}}}%
\put(181,52){{\color{Ink}\circle*{4.6}}}%
\put(191,52){{\color{Grid}\circle*{1.3}}}%
\put(201,52){{\color{Grid}\circle*{1.3}}}%
\put(211,52){{\color{Grid}\circle*{1.3}}}%
\put(139,41.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,44){{\color{Grid}\circle*{1.3}}}%
\put(161,44){{\color{Grid}\circle*{1.3}}}%
\put(171,44){{\color{Grid}\circle*{1.3}}}%
\put(181,44){{\color{Grid}\circle*{1.3}}}%
\put(191,44){{\color{Ink}\circle*{4.6}}}%
\put(201,44){{\color{Grid}\circle*{1.3}}}%
\put(211,44){{\color{Grid}\circle*{1.3}}}%
\put(139,33.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,36){{\color{Grid}\circle*{1.3}}}%
\put(161,36){{\color{Grid}\circle*{1.3}}}%
\put(171,36){{\color{Grid}\circle*{1.3}}}%
\put(181,36){{\color{Grid}\circle*{1.3}}}%
\put(191,36){{\color{Grid}\circle*{1.3}}}%
\put(201,36){{\color{Ink}\circle*{4.6}}}%
\put(211,36){{\color{Grid}\circle*{1.3}}}%
\put(151,28){{\color{Ink}\circle*{4.6}}}%
\put(161,28){{\color{Grid}\circle*{1.3}}}%
\put(171,28){{\color{Grid}\circle*{1.3}}}%
\put(181,28){{\color{Grid}\circle*{1.3}}}%
\put(191,28){{\color{Ink}\circle*{4.6}}}%
\put(201,28){{\color{Grid}\circle*{1.3}}}%
\put(211,28){{\color{Grid}\circle*{1.3}}}%
\put(151,20){{\color{Grid}\circle*{1.3}}}%
\put(161,20){{\color{Grid}\circle*{1.3}}}%
\put(171,20){{\color{Grid}\circle*{1.3}}}%
\put(181,20){{\color{Grid}\circle*{1.3}}}%
\put(191,20){{\color{Grid}\circle*{1.3}}}%
\put(201,20){{\color{Ink}\circle*{4.6}}}%
\put(211,20){{\color{Grid}\circle*{1.3}}}%
\put(139,9.75){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(151,12){{\color{Warm}\linethickness{.8pt}\circle{5}}}%
\put(161,12){{\color{Grid}\circle*{1.3}}}%
\put(171,12){{\color{Grid}\circle*{1.3}}}%
\put(181,12){{\color{Grid}\circle*{1.3}}}%
\put(191,12){{\color{Grid}\circle*{1.3}}}%
\put(201,12){{\color{Grid}\circle*{1.3}}}%
\put(211,12){{\color{Ink}\circle*{4.6}}}%
\put(141,1){\makebox(0,0)[l]{$10\times7$}}%
\put(141,-10){\makebox(0,0)[l]{\scriptsize Selected minor: $\det=-1$}}%
\put(277,86){\makebox(0,0)[l]{\paneltitle{How to read the matrices}}}%
\put(281,67){{\color{Ink}\circle*{4.6}}}%
\put(292,67){\makebox(0,0)[l]{$-1$}}%
\put(281,52){{\color{Warm}\linethickness{.8pt}\circle{5}}}%
\put(292,52){\makebox(0,0)[l]{$+1$}}%
\put(281,37){{\color{Grid}\circle*{1.3}}}%
\put(292,37){\makebox(0,0)[l]{$0$}}%
\put(279,20){{\color{Ink}\rule{4.5pt}{4.5pt}}}%
\put(292,22){\makebox(0,0)[l]{Row used in minor}}%
\end{picture}}%
\end{picture}
\caption{\textbf{Quadratic templates for multiplicities $(2,2)$.} Each dot is one specialized coefficient. A split between the two labels increases the number of columns from four to seven. The marked rows give a nonzero full-column minor in each case.}
\label{fig:matrices}\end{figure}
% END AUTO matrices

For two distinct positive odd frequencies $\alpha=2a+1<\beta=2b+1<d$, take only rows on $a,b,Jb,Ja$. Write $u=a_\alpha$, $v=a_\beta$ and
\[
 A=\widetilde a_{2\alpha},\quad B'=\widetilde a_{2\beta},\quad
 C'=\widetilde a_{\alpha+\beta},\quad D'=\widetilde a_{\alpha-\beta}.
\]
In this order $z=(u,v,\con v,\con u)$ and the local perturbation is
\[
\begin{pmatrix}
 A s&C' p&D' q&0\\ C' p&B't&0&-\con{D'}q\\
 D'q&0&-\con{B'}t&-\con{C'}p'\\
 0&-\con{D'}q&-\con{C'}p'&-\con A s
\end{pmatrix}.
\]
Here $s,t,p,q$ denote local column variables. We have $p'=p$ except in resonance $\alpha+\beta=d$, when $p'$ is independent, $C'=1$ and $B'=\con A$. These 20 rows form a \emph{closed} restriction: no column involving an external variable has a nonzero entry. All variables of support one or two labels occur in at least one such restriction. A local block has 14 columns away from resonance and 20 in resonance.

\begin{lemma}\label{lem:local}
Every such restriction has a nonzero maximal minor on the actual Fourier parameter space, of degree at most 60.
\end{lemma}
\begin{proof}
Compare the four residues $2\alpha,2\beta,\alpha+\beta,\alpha-\beta$ with each other up to sign modulo $2d$. Only the third can be self-conjugate, in resonance; neither $2\alpha$ nor $2\beta$ equals $d$ since $d/2$ is even. For the six pairwise comparisons, the first and second can meet only by resonance, the first and third by $3\alpha+\beta=2d$, the first and fourth by $\beta=3\alpha$, the second and third by $\alpha+3\beta=2d$, and the second and fourth by $3\beta-\alpha=2d$. The third and fourth cannot meet since neither odd frequency is an endpoint. These follow by using $0<\alpha<\beta<d$ to discard zero, repeated and out-of-range solutions.

Intersect the four nonresonant equations two at a time in the displayed order. The successive intersections force $\alpha=d/3,d/2,2d/5,d/5,d/4,0$, respectively; $d/2$ also forces $\alpha=\beta$. None is an admissible odd integer for the present powers of two. Resonance together with another relation forces equality of the two frequencies or $\alpha=d/4$. Thus there are six templates, with independently free complex values except for the indicated equality and conjugacies. The odd positive frequencies of $u,v$ cannot collide with the even ones.

Set $u=1+2i$, $v=3-i$, $(A,B',C',D')=(2+i,3+2i,1+3i,4-i)$ and impose the indicated substitution on the left variable below (in resonance impose both). In ordinary monomial coordinates, write each selected determinant exactly as $10^k(p+iq)$:
% BEGIN AUTO local
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Template & Minor size & $k$ & $p$ & $q$\\\midrule
No equality & 14 & 5 & $63\,708\,614\,112$ & $16\,922\,521\,616$\\
$A=\con{C'}$ & 14 & 7 & $-8\,655\,682\,464$ & $-756\,575\,820$\\
$A=\con{D'}$ & 14 & 3 & $254\,053\,731\,385\,168$ & $-8\,159\,003\,142\,576$\\
$B'=\con{C'}$ & 14 & 8 & $-30\,081\,568$ & $39\,456\,626$\\
$B'=D'$ & 14 & 5 & $159\,488\,783\,278$ & $217\,802\,909\,654$\\
$B'=\con A,\ C'=1$ & 20 & 6 & $2\,240\,784$ & $0$\\
\bottomrule\end{tabular}
\end{center}
% END AUTO local

Use the 20 rows enumerated as above on four indices. The five nonsquare cases take zero-based rows $0$ through $12$ and row $14$; the square case takes all rows. The entries, constructed by \eqref{eq:minor}, are Gaussian integers at these points. Exact elimination yields the displayed nonzero determinants. They are evaluations at admissible Fourier values; no single specialization is required to serve different blocks. The degree bound is $20\cdot3$.
\end{proof}

\section{From bounded minors to a global singular value}\label{sec:cond}

\paragraph{Trivial kernel.} Fix $d$ and one nonzero full-column minor in each actual block in Lemmas~\ref{lem:quad} and~\ref{lem:local}. The finite product of the resulting nonzero polynomials in real Fourier coordinates is nonzero, since the polynomial ring over $\C$ is an integral domain. Outside its zero set all quadratic blocks and all two-orbit restrictions have full column rank. If $T(\ell,q)=0$, closed restriction makes each local subvector zero. Every linear coordinate is seen, so $\ell=0$, and then $Qq=0$ forces $q=0$. This proves the symbolic assertion for genuinely arbitrary lifted vectors, not merely for $q$ constrained to be a product of entries of $\ell$.

For the quantitative assertion, the positive Fourier coefficients $a_1,\ldots,a_{d-1}$ are independent circular complex Gaussians with real and imaginary variances $1/2$. This follows by taking the normalized real cosine and sine coordinates of the standard Gaussian on $H$. The independent real DC coordinate never enters: a zero-frequency even entry has pair sign zero. Nyquist is fixed at $1$ \emph{in the lift only}.

\paragraph{Simultaneous control of the minors.} Each selected determinant has a nonzero real or imaginary part $P$, an integer polynomial in the Fourier real coordinates of degree $m\leq60$. In independent standard normal coordinates a nonzero top-degree coefficient has absolute value at least $2^{-m/2}$. Expanding in products of monic probabilists' Hermite polynomials preserves this coefficient at top degree. Orthogonality and the Hermite factorial norms give $\|P\|_{L^2}\ge2^{-30}$. The Gaussian polynomial small-ball inequality of Carbery and Wright \cite[Thm.~8]{cw}, with their norm parameter set to $2m$ for the $L^2$ form, now gives for $0<t\leq1$
\[
 \Prob\{|\det|\leq t\}\leq \Prob\{|P|\leq t\}\leq C_1t^{1/60}.
\]
Indeed for degree $m\geq1$ the right side before uniformization is $O(m)(t/\|P\|_2)^{1/m}$. For a nonzero constant component the event is empty if $t<1$; at $t=1$ the bound is trivial. There are at most $d^4+d^2$ minors. A union bound and the circular Gaussian tail therefore show, except with probability at most $C_2d^4t^{1/60}+de^{-K^2}$, that every chosen determinant exceeds $t$ in modulus and every Fourier coefficient in use is bounded in modulus by $K$. The determinants need not be independent.

\paragraph{Reassembling the lift.} On this event each row has norm at most $6K^3$, and at most $2K^2$ in $Q$. Using the row counts above and $R<d^4/12$, bound the local operator norms by $40K^3$ and the quadratic-block norms by $40K^2$. The product formula for the singular values of a selected square submatrix, followed by adding rows, gives respective lower bounds
\[
 \alpha_*=\frac{t}{(40K^3)^{19}},\qquad
 \beta_*=\frac{t}{(40K^2)^{16}} .
\]
In particular $\smin(Q)\geq\beta_*$. Write $F=2d^2 K^3\ge\|T\|_F\ge\|L\|$. For $e=T(\ell,q)$, restriction proves that every linear coordinate has absolute value at most $\|e\|/\alpha_*$. Hence
\[
 \|\ell\|\leq d\|e\|/\alpha_*,\qquad
 \|q\|\leq\beta_*^{-1}\big(1+Fd/\alpha_*\big)\|e\|.
\]
The second inequality uses $Qq=e-L\ell$. Since $\alpha_*,\beta_*\leq1$ and $F,d\geq1$, their sum bounds $\|(\ell,q)\|$ by $3Fd\|e\|/(\alpha_*\beta_*)$. The symmetric-coordinate conversion gives
\[
 \frac{\smin(M)}{\|M\|_F}
 \geq\frac{\alpha_*\beta_*}{3\sqrt2\,F^2d}
 =\frac{t^2d^{-5}K^{-95}}{12\sqrt2\,40^{35}}.
\]
This includes the two powers of $F$ from eliminating the linear part and normalizing. At $t=d^{-360}$, $K=d$, the lower threshold is $c d^{-820}$ and failure is at most $C d^{-2}+d e^{-d^2}$. This proves Theorem~\ref{thm:rank}. The exponent $1000$ is not a prediction of typical conditioning.

\section{What the detector measures}\label{sec:dct}

Return to \eqref{eq:obs}; here the true Nyquist coefficient is zero and is not replaced. Put $m=d-1$. Let $D_0$ be the orthogonal DCT-II on $\R^d$ whose constant row is $d^{-1/2}$ and whose other rows have entries $\sqrt{2/d}\cos(\pi k(j+1/2)/d)$, $1\leq k\leq m$. For one observation write $V=D_0Y$ and set $b_k=a_ke^{-\pi i k/n}=r_ke^{i\psi_k}$. Conditional on $\ell$,
\begin{equation}\label{eq:dct}
 V_0=\sqrt2\,a_0+\sigma Z_0,\qquad
 V_k=2\Re(b_ke^{-2\pi i k\ell/n})+\sigma Z_k,\quad 1\le k\le m,
\end{equation}
where the $Z_k$ are independent standard real Gaussians. Indeed inverse Fourier expansion of the pair sum gives
\[
 \frac{2}{\sqrt n}\sum_{k=0}^{n-1}a_k e^{-2\pi i k(\ell+1/2)/n}
              \cos(2\pi k(j+1/2)/n).
\]
The Nyquist term has zero cosine. Pairing conjugate frequencies and using cosine orthogonality gives \eqref{eq:dct}; an orthogonal transformation leaves isotropic noise unchanged.

Character orthogonality implies $\E V_k=0$ and $\E V_k^2=2r_k^2+\sigma^2$ for $k>0$, conditioning throughout on the signal. For a triple of positive frequencies $i,j,k<d$ write $P_{ijk}=r_ir_jr_k$. For $i+j=k$ and $i+j+k=n$, respectively,
\begin{equation}\label{eq:cubes}
 \tfrac12 \E[V_iV_jV_k]=P_{ijk}
 \begin{cases}
  \cos(\psi_i+\psi_j-\psi_k),&i+j=k,\\
  \cos(\psi_i+\psi_j+\psi_k),&i+j+k=n .
 \end{cases}
\end{equation}
In the first case the largest absolute frequency sum is $2k<n$ and only the two indicated sign patterns give zero. In the second the all-plus and all-minus patterns survive; no proper nonempty subset sums to $n/2=d$, since neither one frequency nor the complement of two can equal $d$. Expanding three labeled factors gives the same count for repeated indices. Gaussian contractions add only a Kronecker delta times a first moment at a nonzero frequency, hence zero. The raw cubics thus need no variance correction.

For each independent observation pair use transformed vectors $V,V'$ to form
\begin{align}
 U_0&=(V_0+V'_0)/(2\sqrt2),\nonumber\\
 U_k&=(V_k^2+(V'_k)^2-(V_0-V'_0)^2)/4,\label{eq:features}\\
 U_{ijk}&=(V_iV_jV_k+V'_iV'_jV'_k)/4.\nonumber
\end{align}
Bendory et al.\ \cite[Eq.~(II.4), footnote~1]{bispectrum} estimate unknown noise variance in cyclic alignment from the sample variance of the coordinate sum. The pair-sum detector preserves that sum; $(V_0-V'_0)^2/2$ is the two-observation sample variance in normalized DC coordinates.
The DC difference has law $N(0,2\sigma^2)$ regardless of $a_0$. The features have expectations $a_0,r_k^2$ and the right side of \eqref{eq:cubes}, respectively. Retain the following triples:
\[
\begin{array}{ll}
(1,j,j+1),\quad 1\le j\le m-1 &\text{chain},\\
(2,j,j+2),\quad 2\le j\le m-2 &\text{sign comparisons},\\
(2,m,m),\quad (3,m-1,m)&\text{wraps}.
\end{array}
\]
This gives $1+m+(m-1)+(m-3)+2=3d-4$ features.

\paragraph{Estimating them jointly.}
Compute $B$ from $d,\zeta$ in Theorem~\ref{thm:sample}. Use $B$ disjoint blocks of $b_{\rm obs}=\lfloor N/(2B)\rfloor$ independent pairs, discarding $N-2Bb_{\rm obs}$ observations. For every feature take the median of its $B$ block averages. Denote the answers $\widetilde a_0,\widetilde p_k,\widetilde t_{ijk}$. No population quantity enters this prescription. In particular $b$ bounds the required budget; it is not an input to the estimator.

If $\max r_k\leq K$, $K\geq1$, put $S=K+\sigma$. Conditional on a shift, a positive mode in \eqref{eq:dct} has Gaussian mean $v$ with $|v|\leq2K$. Its sixth moment $v^6+15v^4\sigma^2+45v^2\sigma^4+15\sigma^6$ is at most $64S^6$, and its fourth moment at most $16S^4$. H\"older's inequality gives $\E(V_iV_jV_k)^2\leq64S^6$ even for coincident indices. Therefore $\E U_{ijk}^2\leq16S^6$. Using $(A+B-C)^2\le3(A^2+B^2+C^2)$ and $\E(V_0-V'_0)^4=12\sigma^4$ gives $\E U_k^2<9S^4$; $\operatorname{Var}U_0=\sigma^2/4$. Every feature variance is bounded by $V_*$, independently of the size of $a_0$.

If $b_{\rm obs}\ge b$, Chebyshev's inequality gives block failure probability at most $1/8$ at tolerance $\lambda$ for each feature. Independent blocks and Hoeffding's inequality give bad median probability at most $\exp(-9B/32)\leq e^{-B/4}$. A union bound over fewer than $3d$ features gives, with conditional probability at least $1-\zeta$,
\begin{equation}\label{eq:event}
 \text{all scalar feature estimates differ from their expectations by at most }\lambda.
\end{equation}
No independence of estimates across features or sub-Gaussian tail for a cubic has been assumed.

\section{Closing an even phase chain}\label{sec:phase}

Return the zero signal if any estimated power is nonpositive. Otherwise take $\widetilde r_k=\sqrt{\widetilde p_k}$; also return zero on a singular required denominator. Normalize each cubic by its three estimated magnitudes and clip to $[-1,1]$. The chain, comparison and wrap cosines are denoted by $c_j,q_j,h_1,h_2$ at population values; tildes indicate estimates. Define signed phase differences and prefixes by
\[
 \delta_j=\psi_1+\psi_j-\psi_{j+1},\qquad
 S_1=0,\quad S_k=\sum_{j<k}\delta_j,\quad \alpha=\psi_1 .
\]
Phase identities are modulo $2\pi$. Then $\psi_k=k\alpha-S_k$, $c_j=\cos\delta_j$, and $q_j=\cos(-\delta_1+\delta_j+\delta_{j+1})$. Recover unsigned chain angles $\widetilde\beta_j=\arccos\widetilde c_j$. Normalize the first sign to $+1$. Test the four sign pairs for $\widetilde\beta_2,\widetilde\beta_3$ against $\widetilde q_2$, choosing the least absolute residual. For $k=4,\ldots,m-1$, test the two signs of $\widetilde\beta_k$ against $\widetilde q_{k-1}$ with the preceding signs fixed. Use any fixed rule for ties. Reflection transforms $b_k$ into $\con b_k$, so first-sign normalization only chooses a dihedral representative.

\paragraph{Recovering the last angle.} The missing terminal frequency relation matters. For odd length $2d-1$ one has $1+m+m=2d-1$; at even length $2d$ no signs of that triple sum to zero modulo $2d$ when $d\ge5$. Instead form
\[
 A_0=\delta_1+2S_m,\quad A_1=S_3+S_{m-1}+S_m,\quad
 \Delta=A_0-A_1=\delta_{m-1}-\delta_2,\quad W=n\alpha-A_0 .
\]
Equation~\eqref{eq:cubes} gives $h_1=\cos W$ and $h_2=\cos(W+\Delta)$. Use the signed estimates to calculate $\widetilde\Delta$ from \emph{two} angles, then set
\begin{align}
 \widetilde c&=\widetilde h_1,\qquad
 \widetilde s=(\widetilde h_1\cos\widetilde\Delta-\widetilde h_2)/
                           \sin\widetilde\Delta,\label{eq:solve}\\
 \widetilde W&=\operatorname{atan2}(\widetilde s,\widetilde c),\qquad
 \widetilde\alpha=(\widetilde W+\widetilde A_0)/n,\qquad
 \widetilde\psi_k=k\widetilde\alpha-\widetilde S_k.\nonumber
\end{align}
Return zero on an undefined argument. Accumulate the prefixes once. Finally set $\widetilde a_k=\widetilde r_k e^{i(\widetilde\psi_k+\pi k/n)}$, fill conjugates, use $\widetilde a_d=0$ and the estimated DC, and invert the unitary DFT. Changing a lift of $W$ by $2\pi$ changes $\alpha$ by $2\pi/n$, just a cyclic shift. At $d=4$ the two wrap triples coincide up to permutation, giving $\Delta=0$ identically. The dimension restriction is needed here. Figure~\ref{fig:wraps} illustrates how the second wrap distinguishes two choices of $W$ at $d=5$.

% BEGIN AUTO wraps
\begin{figure}[!htb]\centering\small
\setlength{\unitlength}{1pt}\begin{picture}(420,104)%
\put(3,95){\makebox(0,0)[l]{\paneltitle{Two angles with the same first cosine}}}%
\put(97,48){{\color{Grid}\circle{68}}}%
\put(0,0){{\color{Grid}\linethickness{.5pt}\polyline(58,48)(136,48)}}%
\put(0,0){{\color{Grid}\linethickness{.5pt}\polyline(97,9)(97,85)}}%
\put(0,0){{\color{Warm}\linethickness{.6pt}\polyline(82.851,17.0839)(82.851,78.9161)}}%
\put(0,0){{\color{Ink}\linethickness{.8pt}\polyline(97,48)(82.851,78.9161)}}%
\put(0,0){{\color{Ink}\linethickness{.8pt}\polyline(97,48)(82.851,17.0839)}}%
\put(82.851,78.9161){{\color{Ink}\circle*{5}}}%
\put(82.851,17.0839){{\color{Warm}\linethickness{.9pt}\circle{5.5}}}%
\put(76.851,81.9161){\makebox(0,0)[r]{$W$}}%
\put(76.851,14.0839){\makebox(0,0)[r]{$-W$}}%
\put(192,95){\makebox(0,0)[l]{\paneltitle{Normalized wrap readings}}}%
\put(195,62){\makebox(0,0)[l]{Candidate}}%
\put(291,62){\makebox(0,0)[]{First}}%
\put(360,62){\makebox(0,0)[]{Second}}%
\put(0,0){{\color{Grid}\linethickness{.5pt}\polyline(193,52)(398,52)}}%
\put(195,39){\makebox(0,0)[l]{$W$}}%
\put(291,39){\makebox(0,0)[]{$-0.4161$}}%
\put(360,39){\makebox(0,0)[]{$1.0000$}}%
\put(195,22){\makebox(0,0)[l]{$-W$}}%
\put(291,22){\makebox(0,0)[]{$-0.4161$}}%
\put(360,22){\makebox(0,0)[]{$-0.6536$}}%
\end{picture}
\caption{\textbf{One wrap leaves two candidate angles.} In the $d=5$ diagnostic, $\delta=(0.4,1.2,-0.8)$ and $\alpha=0.4$ radians. The two candidates $W$ and $-W$ yield the same $h_1$; their $h_2$ values differ by $1.6536$. This is a noiseless calculation, not an empirical accuracy guarantee.}
\label{fig:wraps}\end{figure}
% END AUTO wraps

\begin{lemma}[Deterministic stability]\label{lem:stability}
Suppose $0<a\leq\min r_k$, $\max r_k\leq K$, $a\leq1\leq K$ and $0<\tau\leq1/d$. Suppose each of the following sines has modulus at least $\tau$:
\begin{gather}
 \sin\delta_j\ (1\le j\le m-1),\qquad
 \sin(\delta_j-\delta_1)\ (2\le j\le m-1),\nonumber\\
 \sin(\delta_2+\delta_3),\qquad \sin(\delta_{m-1}-\delta_2).\label{eq:sines}
\end{gather}
Under \eqref{eq:event}, if $\lambda=a^3\eta/32$ and $\eta\leq\tau^3/128$, the estimated signal satisfies $\dist(x,\widetilde x)\leq64K\sqrt d\,\eta/\tau^2$.
\end{lemma}
\begin{proof}
Write $u=\lambda/a^2\leq1/4$. Each magnitude ratio $\widetilde r_k/r_k$ lies in $[\sqrt{1-u},\sqrt{1+u}]$, and $|\widetilde r_k-r_k|\leq\lambda/a$. For the product of three radii, $\widetilde P\geq P/2$ and $|P/\widetilde P-1|\leq4u$ by the same interval bounds. Thus error in each normalized cubic is at most $2\lambda/a^3+4\lambda/a^2\leq\eta$. Clipping does not increase error. Along the interval from true to estimated chain cosine, the sine squared stays at least $\tau^2-2\eta\geq\tau^2/2$. Therefore each unsigned angle error is at most $e=2\eta/\tau$.

For the initial sign pair the absolute differences in the three wrong cosine predictions from the true prediction are
\begin{gather*}
 2|\sin(\delta_3-\delta_1)\sin\delta_2|,\quad
 2|\sin(\delta_2-\delta_1)\sin\delta_3|,\\
 2|\sin\delta_1\sin(\delta_2+\delta_3)|.
\end{gather*}
These follow by changing each sign or both and subtracting cosines. At every later step the analogous difference is $2|\sin(\delta_{k-1}-\delta_1)\sin\delta_k|$. Each gap is at least $2\tau^2$. For every sign choice the perturbation in its residual is at most $3e+\eta\leq7\eta/\tau<\tau^2$. The nearest-residual decisions are consequently correct by induction. Choose the reflected representative if necessary; now each signed angle error is at most $e$ for suitable lifts.

We have $|\widetilde\Delta-\Delta|\le2e$ and $|\sin\widetilde\Delta|\geq\tau/2$. Subtract the true relation in \eqref{eq:solve} and use $|\sin W|,|\cos W|\leq1$. The sine error is at most $(2\eta+2|\widetilde\Delta-\Delta|)/(\tau/2)\leq20\eta/\tau^2$, while cosine error is at most $\eta$. The recovered pair is within $21\eta/\tau^2<1/4$ of a unit vector. Along the line segment to it the argument has gradient norm at most $2$, so the angular error is at most $42\eta/\tau^2$ modulo $2\pi$. Use the closest lift of $W$; this corresponds to an allowed shift. The error in $\widetilde A_0$ is at most $(2m-1)e$. Since $k/n<1/2$, adding its contribution and that of the prefix gives
\[
 |\widetilde\psi_k-\psi_k|
 \leq 21\eta/\tau^2+2de\leq 25\eta/\tau^2 .
\]
No principal angles have been compared across a branch cut. Each Fourier coefficient then has error at most $\lambda/a+25K\eta/\tau^2$ except for DC, of error at most $\lambda$, and the fixed zero Nyquist mode. Parseval and conjugate multiplicity give $\lambda+\sqrt{2d}(\lambda/a+25K\eta/\tau^2)\leq64K\sqrt d\,\eta/\tau^2$.
\end{proof}

\paragraph{Probability and cost.}
The independent positive-frequency powers $r_k^2$ are exponential of mean one and the phases are independent uniform angles, also independent of the radii. The integer torus map from $(\psi_1,\ldots,\psi_m)$ to $(\alpha,\delta_1,\ldots,\delta_{m-1})$ has integer inverse $\psi_k=k\alpha-S_k$. It preserves Haar probability, so these new angles are independent uniform. Every one of the $2d-3$ forms in \eqref{eq:sines} is a nonzero integer linear form for $d\geq5$, hence uniform, though not necessarily independent of other forms. If $U$ is uniform, $\Prob(|\sin U|<\tau)=2\arcsin(\tau)/\pi\leq\tau$. Thus the bad phase probability is at most $(2d-3)\tau\leq\rho/2$. The lower and upper radius failures have probabilities at most $(d-1)a^2$ and $(d-1)e^{-K^2}$, each at most $\rho/4$. The good signal event has probability at least $1-\rho$.

On this event \eqref{eq:event} holds with conditional probability at least $1-\zeta$, and Lemma~\ref{lem:stability} gives error at most $\epsilon$. This proves the probability statement of Theorem~\ref{thm:sample}, with joint failure at most $\rho+\zeta$. Substitution uses $a^{-6}=O(d^3\rho^{-3})$ and $\eta^{-2}=O(d^6\rho^{-6}+K^2d^5\rho^{-4}\epsilon^{-2})$, giving \eqref{eq:budget}. Compute one fast DCT per observation, retain sums for one block at a time and keep the $B$ means per feature for linear-time median selection. The storage excludes the input stream. A dense DCT also works in $O(Nd^2)$ operations. Each sign step and prefix update is constant work. These counts concern arithmetic and transcendental evaluations, not bit complexity.

The quantitative point is polynomial control, not the size of the sufficient budget in practice. At $d=5$, $\rho=\zeta=\epsilon=0.1$ and $\sigma=1$ it is about $5.36\times10^{35}$ observations. A small-sample experiment cannot test this sufficiency threshold. Small Fourier magnitudes, competing signs and nearly parallel wrap relations are genuine sources of instability. No uniform stability over all signals, unknown projection, nonuniform shifts, heterogeneous signals, or practical superiority follows.

\section{A boundary of the local sign rule}\label{sec:boundary}

The separation conditions in Lemma~\ref{lem:stability} concern a particular chain and two particular wraps. They are sufficient, not necessary. We record the fixed-signal alternative and its computational cost so that a wider conditioning domain is not confused with a faster algorithm. Exhaustive sign search and invariant fitting have precedents \cite{edidin,bkbe,bispectrum}.

Use all unique sorted positive triples $i,j,k<d$ with $i+j=k$ or $i+j+k=n$; let $M_3$ be their number. For a normalized branch of signed chain angles, form the prefixes $S_k$ as before and let $T=n\alpha$. Its non-wrap predictions in raw cubic units are independent of $T$. A wrap prediction is
\[
 P_{ijk}(\cos C_{ijk},\sin C_{ijk})\cdot(\cos T,\sin T),\qquad
 C_{ijk}=S_i+S_j+S_k .
\]
Denote the full prediction vector by $f_e(T)$ for sign branch $e$, and the matrix of its weighted wrap rows by $A_e$. The exact single-chain estimator enumerates all $2^{d-3}$ branches and, for each, minimizes the squared cubic residual over the unit circle. It picks the least residual using observed radii, unsigned chain angles and cubics. No signal-dependent parameter is used for selection.

Write $(e_*,T_*)$ for the true solution with the first sign positive. For true radii and unsigned angles define
\[
 \Gamma=\min_{e\ne e_*}\min_T\|f_e(T)-f_{e_*}(T_*)\|_2,\quad
 w=\smin(A_{e_*}),\quad s=\min_j|\sin\delta_j|.
\]
Assume $0<a\leq\min r_k\leq\max r_k\leq K$, $a\leq1\leq K$ and $s,w>0$. Suppose all feature errors are bounded by $\lambda$. Set
\[
 q=\lambda/a,\quad \eta'=6\lambda/a^3,\quad e_0=2\eta'/s,\quad
 H_0=4K^2q+3d(K+q)^3 e_0,\quad E_0=\sqrt{M_3}(\lambda+H_0).
\]
If $\lambda\leq a^2/4$, $\eta'\leq s^2/4$ and $2E_0<\Gamma$, the exhaustive estimator chooses the correct branch and
\begin{equation}\label{eq:frame}
 \dist(x,\widetilde x)\leq
 \lambda+\sqrt{2(d-1)}\,[q+K(de_0+\pi E_0/(2w))].
\end{equation}
Indeed, magnitude errors are at most $q$; relative magnitudes are at most $\sqrt{5/4}$ of their true values. Telescoping a triple product gives error at most $4K^2q$. The normalization and arccos bounds from Lemma~\ref{lem:stability} give chain-angle errors at most $e_0$. Couple the estimated and true versions of \emph{each} sign branch at the same $T$. Every prefix changes by at most $de_0$, giving prediction error at most $H_0$ per triple. Thus the true branch at $T_*$ has residual at most $E_0$, and a wrong branch has residual at least $\Gamma-E_0>E_0$. On the selected true branch, the population vectors at $T_*$ and the chosen $\widetilde T$ differ by at most $2E_0$. Only the wrap coordinates can differ. The chordal error of the fitted unit vector is at most $2E_0/w$, hence the shorter angular error at most $\pi E_0/w$. Since $k/n<1/2$, the lifted phase error is at most $de_0+\pi E_0/(2w)$. Parseval proves \eqref{eq:frame}. The median argument for all $F=d+M_3$ scalar features is unchanged with $B=2\lceil4\log(2F/\zeta)\rceil+1$ and the same observable partition. This is a fixed-signal conditional guarantee. It does not control $\Gamma$ under the Gaussian law.

The redundant wrap frame admits a separate estimate. For $d\geq6$, let $l=\lfloor(d-1)/5\rfloor$. The $l$ triples $(d-i,d-l-i,l+2i)$, $1\leq i\leq l$, each sum to $2d$ and use $3l$ distinct indices since $d-2l>3l$. Thus their phase sums $\theta_i$ are independent uniform angles for the Gaussian signal. Up to a common rotation and reflection the unweighted rows have these angles, so the smaller eigenvalue of their Gram matrix is $(l-|\sum_i e^{2i\theta_i}|)/2$. Hoeffding's inequality applied separately to both coordinates gives failure probability at most $4e^{-l/16}$ for a lower bound $l/4$. Conditional on $\min r_k\geq a$ the phases still have this law and row weights are at least $a^3$. Adding the remaining rows gives $w\geq a^3\sqrt l/2$ with that failure bound. It can be vacuous for small $d$ and leaves the branch margin and exponential cost untouched.

\paragraph{An exact example at length sixteen.}
Take $d=8$, all seven positive magnitudes one, $a_0=0.2$, $T_*=0$, and $\delta=(2,2,-3,4,-1,2)\pi/8$. Use $\psi_k=-S_k$. Then $\sin(\delta_2-\delta_1)=\sin(\delta_6-\delta_2)=0$. Nevertheless every wrong sign branch is separated by a non-wrap triple. In units of $\pi/8$ the $(2,2,4)$ comparison forces $\delta_2=+2$ while leaving $\delta_3=\pm3$. The $(2,3,5)$ comparison then forces $(-3,+4)$ for $(\delta_3,\delta_4)$, $(2,4,6)$ forces $\delta_5=-1$, and $(2,5,7)$ forces $\delta_6=+2$. These are comparisons modulo 16 up to change of sign, since equality of cosine residues means $u\equiv\pm v\pmod {16}$. Figure~\ref{fig:witness} shows the surviving branches and wrap directions. The accompanying length-16 certificate records a violated comparison for each of the 31 other branches. The smallest spacing between distinct cosines on this grid is $1-\cos(\pi/8)$, so $\Gamma$ is at least this large. The wrap triples in lexicographic order have $C_{ijk}$ equal modulo 16 to $14,14,12,9,14$ in the same units. Two of their rows are separated by $\pi/4$, so $w\geq\sqrt{1-1/\sqrt2}$. Also $s\ge\sin(\pi/8)>0$. The strict positive neighborhood allowed by \eqref{eq:frame} is a statement about the conditioning hypotheses, not a typical-signal improvement over Theorem~\ref{thm:sample}.

% BEGIN AUTO witness
\begin{figure}[!htb]\centering\small
\setlength{\unitlength}{1pt}\begin{picture}(422,116)%
\put(1,108){\makebox(0,0)[l]{\paneltitle{Sign branches surviving each comparison}}}%
\put(270,108){\makebox(0,0)[l]{\paneltitle{Five rows, three directions}}}%
\put(4,85){\makebox(0,0)[l]{Initial}}%
\put(65,82){{\color{Ink}\rule{99.2pt}{6pt}}}%
\put(170.2,85){\makebox(0,0)[l]{32}}%
\put(4,69){\makebox(0,0)[l]{$(2,2,4)$}}%
\put(65,66){{\color{Ink}\rule{49.6pt}{6pt}}}%
\put(120.6,69){\makebox(0,0)[l]{16}}%
\put(4,53){\makebox(0,0)[l]{$(2,3,5)$}}%
\put(65,50){{\color{Ink}\rule{12.4pt}{6pt}}}%
\put(83.4,53){\makebox(0,0)[l]{4}}%
\put(4,37){\makebox(0,0)[l]{$(2,4,6)$}}%
\put(65,34){{\color{Ink}\rule{6.2pt}{6pt}}}%
\put(77.2,37){\makebox(0,0)[l]{2}}%
\put(4,21){\makebox(0,0)[l]{$(2,5,7)$}}%
\put(65,18){{\color{Ink}\rule{3.1pt}{6pt}}}%
\put(74.1,21){\makebox(0,0)[l]{1}}%
\put(326,60){{\color{Grid}\circle{66}}}%
\put(0,0){{\color{Grid}\linethickness{.5pt}\polyline(290,60)(362,60)}}%
\put(0,0){{\color{Grid}\linethickness{.5pt}\polyline(326,25)(326,95)}}%
\put(0,0){{\color{Ink}\linethickness{1pt}\polyline(326,60)(295.512,47.3714)}}%
\put(295.512,47.3714){{\color{Ink}\circle*{4.5}}}%
\put(288,48){\makebox(0,0)[r]{$9$}}%
\put(0,0){{\color{Ink}\linethickness{1pt}\polyline(326,60)(326,27)}}%
\put(326,27){{\color{Ink}\circle*{4.5}}}%
\put(326,16){\makebox(0,0)[]{$12$}}%
\put(0,0){{\color{Ink}\linethickness{1pt}\polyline(326,60)(349.335,36.6655)}}%
\put(349.335,36.6655){{\color{Ink}\circle*{4.5}}}%
\put(355,30){\makebox(0,0)[l]{$14$ $(\times3)$}}%
\end{picture}
\caption{\textbf{Exact sign and wrap checks at $n=16$.} Left: after fixing the first sign, four non-wrap comparisons exclude all 31 wrong branches. Right: the angles $C_{ijk}$ are labeled in units of $\pi/8$; three rows coincide at 14. The directions at 12 and 14 alone give the stated lower bound for $w$.}
\label{fig:witness}\end{figure}
% END AUTO witness

\paragraph{Practical comparison.}
A same-input diagnostic used $d=8,12$, 32 unscreened Gaussian signals per dimension repeated at $\sigma=2,4,6$, and 99,990 retained observations out of 100,000 per trial. The variants used the same powers, cubics, unknown-variance correction, zero-on-nonpositive-power failure rule and, for the compared reanchored methods, the same four possible anchors. Table~\ref{tab:negative} compares exhaustive fitting with a Viterbi-initialized, amplitude-weighted fit to all equations, adapted from the \href{https://github.com/AmnonBa/projected-MRA/tree/main/irls}{odd-length code} of \cite{bkbe}. Our even wrap fit, failure rule and reanchoring differ from their experiment. The comparator won four cells by median error and tied one at $1$. In the remaining cell ($d=12,\sigma=4$), exhaustive fitting had the lower median ($0.2354$ against $0.2644$) but fewer errors below $0.2$ (12 against 13 out of 32). For this cell, a paired 95\% percentile bootstrap interval for the difference of medians (exhaustive minus comparator) was $[-0.2754,0.1055]$. Each of the 10,000 resamples used the same 32 resampled signal indices for both methods. These data show no general practical advantage; \eqref{eq:frame} does not cover reanchoring. The numerical circle fit normalizes coefficients because absolute thresholding discarded stationary points at small amplitudes. Its floating-point roots are not certified.

% BEGIN AUTO benchmark
\begin{table}[!htb]\centering\small
\caption{\textbf{Same-input diagnostic.} Both fits use up to four anchors. Lower median error is better; the right columns count successes on the same 32 signals. Values come from the archived comparison, not from the sufficient sample bound.}
\label{tab:negative}\smallskip
\begin{tabular}{@{}rrrrrr@{}}\toprule
& & \multicolumn{2}{c}{Median relative orbit error} & \multicolumn{2}{c}{Errors below $0.2$ (of 32)}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}$d$ & $\sigma$ & Exhaustive & Comparator & Exhaustive & Comparator\\\midrule
8 & 2 & 0.0510 & 0.0389 & 28 & 28\\
8 & 4 & 0.3430 & 0.3154 & 8 & 10\\
8 & 6 & 0.7162 & 0.6255 & 3 & 1\\
\addlinespace[2pt]
12 & 2 & 0.0784 & 0.0417 & 25 & 26\\
12 & 4 & 0.2354 & 0.2644 & 12 & 13\\
12 & 6 & 1.0000 & 1.0000 & 1 & 2\\
\bottomrule\end{tabular}
\end{table}
% END AUTO benchmark

\paragraph{Proof files.} The editable supplement includes the 19 quadratic and six local certificate matrices, their selected rows and their exact determinants in \path{controls/projected_mra/template_certificates.json}. From the supplement root, run \texttt{sh controls/run.sh fresh-results} to reconstruct the matrices, replay \path{controls/projected_mra/verify_checks.py}, and check the length-16 witness in \path{controls/mra_practical_attempt/CONDITIONING_CERTIFICATE.json}.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}